\documentclass{amsart}
\usepackage[a4paper,margin=0.98in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\usepackage{graphicx}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\adj}{\operatorname{adj}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cH}{\mathcal H}
\title[Cyclotomic codes for reads and writes]{Cyclotomic codes for online batch reads\\ and three-write updates}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\hypersetup{pdftitle={Cyclotomic codes for online batch reads and three-write updates},pdfauthor={C. M. Hong}}
\date{24 December 2026\quad \href{https://doi.org/10.5281/zenodo.25606486}{doi:10.5281/zenodo.25606486}}
\begin{document}
\begin{abstract}
A server stores one linear measurement of six symbols over a prime field. The next request can depend on every previous server assignment. We give an explicit family with $h=p^2-p+1$ servers that answers any $\lfloor\beta h\rfloor$ such requests on disjoint sets of at most three servers, for every fixed $\beta<1/3$ and all sufficiently large primes $p$. The limiting fraction is optimal at this length. The proof combines an online selection rule for families of triples with a geometric count. The columns are the $h$th roots of unity in $\mathbb F_{p^6}$. Each nonzero target has $p^3/6+O(p^{5/2})$ representations of weight three, and any plane in projective space contains at most four columns. Used as a parity check, the matrix retains covering radius three after any one column deletion for every prime $p\ge5$. This last assertion uses computation through $p=79$. For the 21-column case we give a 1,345-byte table of minimum-change updates and a formal certificate of single-lock feasibility.
\end{abstract}
\maketitle

\section{Two uses of a column set}
Suppose each server stores one linear measurement of six symbols. Each incoming request specifies a linear form to recover, and a server used once cannot be read again. A second use of the same columns asks how to update a stored syndrome when some physical positions are locked. Both tasks require short representations, but the constraints differ. In the first task the scheduler chooses the occupied positions. In the second the encoder must accept an externally specified lock set.

\paragraph{Why the distinction matters.}
At $p=5$ every nonzero linear form can be read in two disjoint ways. Nevertheless, after a first request requiring three servers, an adversary can always name a second form that the remaining servers cannot supply in three reads. For large primes the same family approaches one adaptive request per three servers. The scheduler obtains this improvement by protecting the supply of options for every possible next request.

\paragraph{Notation.}
Take a prime $p\ge5$. Put $K=\F_{p^6}$, $h=p^2-p+1$, $H=\{x\in K^\times:x^h=1\}$ and let
\[
 \cH_U:\F_p^U\longrightarrow K,\qquad e\longmapsto\sum_{x\in U}e_x x
 \qquad(U\subset H).
\]
Here and below $\subset$ permits equality. In a register storing $\cH_H(e)$, a change of logical state by $y$ requires increments with syndrome $y$. If a set $B$ is locked, only $U=H\setminus B$ can receive increments. A guarantee of at most three changes means that every $y$ has a preimage of Hamming weight at most three. It implies surjectivity and is equivalent under surjectivity to covering radius at most three for $\ker\cH_U$. Removing check columns corresponds to shortening the kernel code.

Write $A_j(y)$ for the number of vectors of weight exactly $j$ with syndrome $y$ on the full set $H$. Thus a support with specified coefficients is counted once. Let $A_{3,x}(y)$ count those weight-three vectors using $x$.
\pdfbookmark[2]{Theorem 1}{res1}
\begin{theorem}\label{main}
For every prime $p\ge5$ the code $\ker\cH_H$ has dimension $h-6$ and covering radius three. Each nonzero syndrome has two representations of weight at most three with disjoint supports. In particular the radius remains three after deleting any single check column. The assertion for $5\le p\le79$ uses the finite verification in Section~\ref{finite}.

Uniformly in $y\ne0$ as $p$ tends to infinity,
\begin{equation}\label{uniform}
 A_3(y)=p^3/6+O(p^{5/2}).
\end{equation}
For $p\ge83$ define
\[
 L_p=\frac{(h-10p)(p-18-7\sqrt p)}6,\qquad U_p=\frac{p+7\sqrt p}2.
\]
Then $A_3(y)\ge L_p$ for all $y\ne0$. Every set of $b$ locked positions preserves radius three if
\begin{equation}\label{del}
 b p<L_p\quad\text{or}\quad b U_p+10p^2<L_p.
\end{equation}
In particular, for fixed $0\le\eta<1/3$ and all sufficiently large primes this holds for all $b\le\eta h$.
\end{theorem}
The fraction $1/3$ is a sufficient asymptotic bound. We do not determine the maximum number of locks. The estimate for $A_3$ controls the size of the entire weight-three list, including syndromes already represented at weight one. It gives no uniqueness guarantee for decoding channel errors.

\paragraph{From updates to reads.}
The direct strategy of treating used servers as locks gives any fixed request fraction below $1/9$ (Corollary~\ref{batch}). Theorem~\ref{online} raises this fraction to any constant below $1/3$. Two further arguments are needed. Lemma~\ref{plane} limits the number of ways to complete a pair of columns. Lemma~\ref{select} gives a deterministic online rule that controls how the degrees of all remaining recovery lists evolve. The small-field classification in Theorem~\ref{class} and the controller in Theorem~\ref{catalog} show what can be done with the shortest member of the family. At that length even the second adaptive read can fail.

\paragraph{Related work.}
Saturating sets give the geometric formulation of the covering problem. In $\mathrm{PG}(5,p)$, the two-ovals-plus-line construction uses only $3p+1$ points \cite[Construction S and Remark 1]{DMP}. Pavese \cite{Pavese,Pavese26} studies stronger plane restrictions. In particular, \cite[Theorem 1.1(iii)]{Pavese26} gives $p^2-p+2$ points of $\mathrm{PG}(5,p)$ with at most three in a plane for $p\ge 4$. The four-point bound here concerns the specified cyclotomic columns. It controls intersections of recovery lists in the online argument alongside the representation estimates. Here the design objective includes both locked positions and a hard weight bound. The wet paper model studies positions unavailable to an encoder \cite{MB}. For generalized Zetterberg codes see \cite{SHO,SLHO,XY}. At extension degree six the full norm-one group has $p^3+1=(p+1)h$ elements. Covering by the full group alone gives no corresponding assertion for the subgroup of index $p+1$.

Functional batch codes use disjoint recovery sets for multisets of linear requests \cite{ZYE,YY,KRS}. We keep the data dimension at six, vary the alphabet, impose locality three and require an immediate assignment for each request. The optimality in Theorem~\ref{online} refers to the limiting number of requests per server at this length. Our argument does not minimize length for the ordinary covering problem.

The small-recovery-set problem is explicit in Oksner et al.\ \cite{OHRS}, who study binary length bounds. D\"uzg\"un et al.\ \cite{onlineprior} distinguish online recovery from several other recovery models for linear batch codes. Here the requested objects range over all linear forms and the assignments are irrevocable within a batch. Barouch Essayag and Zabokritskiy \cite[Theorem 1.1(a)]{full} consider a code storing all $q^s-1$ nonzero linear forms, with disjoint recovery sets of size at most two. At $s=6$ and $q=p$, that array has $p^6-1$ servers. The difference in length changes the elementary lower bound on the number of reads per request.

\paragraph{Reading guide.}
The matrix argument in Sections 3--7 counts representations through a specified column. Readers interested in scheduling can take Theorem~\ref{main} and the incidence estimates of Section 7 as inputs to Section~\ref{onlinesec}. The finite register in Sections 11--14 can be checked directly without the asymptotic estimates.

\section{Columns and small weights}
Since $p^3\equiv-1\pmod h$, the order of $p$ modulo $h$ divides six. It does not divide three since $h>2$, or two since $\gcd(h,p^2-1)=\gcd(3,p-2)$. A generator of $H$ therefore has degree six. Its first six powers starting at exponent zero span $K$, and indexing by successive powers gives a cyclic code. Also $\gcd(h,p-1)=1$, so different columns determine different projective points. For any $U$ at most
\[
 1+h(p-1)+\binom h2(p-1)^2 < 1+p^3+p^6/2 <p^6
\]
syndromes have weight at most two. This proves the lower bound on the radius whenever the check is onto.

For completeness, a relation on three distinct columns can be scaled to $1+a u+b v=0$ with $a,b\in\F_p^\times$ and $1,u,v$ distinct in $H$. Apply the $p^3$ power and multiply $1+a u$ by $1+a/u$. It follows that
\[
 a u^2+(1+a^2-b^2)u+a=0.
\]
Thus $u$ and then $v$ lie in $H\cap\F_{p^2}^\times$. This intersection has order $\gcd(3,p-2)$. When the order is three, every coset of the cube roots of unity gives precisely one support with $p-1$ relations, since two distinct columns are independent. Consequently
\[
 A_3(0)=\begin{cases}h(p-1)/3 & p\equiv2\pmod3,\\0 & p\equiv1\pmod3.\end{cases}
\]
The minimum distance is three in the first case and at least four in the second.

\section{An equal-diagonal matrix model}
A three-term representation carries one extra scalar, the sum of its coefficients. We put that scalar on the diagonal of a matrix and the six conjugates of the requested value off the diagonal. Each allowed column then lifts to rank one. Subtracting one specified term leaves a rank-two problem with a single quadratic test.

Work over $\overline{\F}_p$ with indices modulo three. Let $J$ send the $i$th coordinate vector to the $(i+1)$st. Write $X^{(p)}$ for entrywise powering and put
\[
 \Phi(X)=J(X^{(p)})\tr J^{-1},\qquad
 M_y(s)=sI+Y,\quad
 Y=\begin{pmatrix}
 0&y&y^{p^5}\\ y^{p^3}&0&y^{p^4}\\ y^{p^2}&y^p&0
 \end{pmatrix}.
\]
The fixed matrices with constant diagonal are precisely $M_y(s)$ for $y\in K$ and $s\in\F_p$. Indeed, the off-diagonal positions form the cycle $01,21,20,10,12,02$ and the common diagonal is fixed by the $p$th power. The construction is $\F_p$-linear in $(y,s)$.

\pdfbookmark[2]{Lemma 2}{res2}
\begin{lemma}\label{rankone}
The fixed rank-one matrices of diagonal one are exactly $P(x)=M_x(1)$ for $x\in H$. Write $P(x)=u b\tr$. Then $b_i=1/u_i$ and for some $\lambda\ne0$,
\begin{equation}\label{swap}
 J b^{(p)}=\lambda u,\qquad J u^{(p)}=\lambda^{-1}b.
\end{equation}
\end{lemma}
\begin{proof}
A matrix of diagonal one has rank one precisely when its opposite entries multiply to one and the product along $01,12,20$ is one. Necessity follows from the ratios $u_i/u_j$. For sufficiency choose $u_0=1$ and recover $u_i$ from entry $i0$. These conditions require $x^{p^3+1}=x^{1+p^2+p^4}=1$. Since $1+p^2+p^4=h(p^2+p+1)$ and $\gcd(p+1,p^2+p+1)=1$, their common solutions form $H$. Equality of the two factorizations of $\Phi(P)=P$ gives \eqref{swap}.
\end{proof}

\section{The rank-two decomposition}
For vectors $v,w$ with all entries nonzero define the vector space
\[
 \mathcal L(v,w)=\{X:Xv=0,\ w\tr X=0,\ X_{00}=X_{11}=X_{22}\}.
\]
Set $n_i=w_i v_i$ and
\[
 \Delta(n)=2\sum_i n_i^2-\left(\sum_i n_i\right)^2
           =(n_2-n_0-n_1)^2-4n_0 n_1.
\]
\pdfbookmark[2]{Lemma 3}{res3}
\begin{lemma}\label{pencil}
The space $\mathcal L(v,w)$ has dimension two. Its rank-one lines are indexed by the distinct square roots of $\Delta(n)$ over the algebraic closure. Suppose also
\begin{equation}\label{recip}
 Jw^{(p)}=\lambda v,\qquad Jv^{(p)}=\lambda^{-1}w.
\end{equation}
Then $\Delta(n)\in\F_p$. The space has two distinct rank-one matrices of diagonal one fixed by $\Phi$ precisely when $\Delta(n)$ is a nonsquare in $\F_p$. In that case each fixed rank-two member is a unique linear combination of the two, with both coefficients in $\F_p^\times$.
\end{lemma}
\begin{proof}
Multiplication on the left by $\diag(w)$ and on the right by $\diag(v)$ makes all row and column sums zero. Such matrices form a four-dimensional space since their top left $2$ by $2$ block is free and determines the rest. Those with zero diagonal are multiples of
\[
 \begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
\]
The diagonal map thus has rank three. Restricting the diagonal to the line spanned by $n$ leaves dimension two.

A rank-one member cannot have zero diagonal. In the scaled matrix its two factors each have sum zero, hence at least two entries in their supports. Disjoint supports in three coordinates are impossible. Normalize the original diagonal to one and write its entries as $t_i/t_j$. Put $a_i=w_i t_i$ and $d_i=v_i/t_i$. The conditions become
\[
 \sum a_i=\sum d_i=0,\qquad a_i d_i=n_i.
\]
The cyclic minors $a_i d_{i+1}-a_{i+1}d_i$ all have the same value $\omega$ because the two sums vanish. Since $a_0 d_1+a_1 d_0=n_2-n_0-n_1$, we get $\omega^2=\Delta(n)$. Conversely set
\[
 r=\frac{n_2-n_0-n_1+\omega}{2n_1},\qquad
 a=(r,1,-1-r)\tr,\qquad d_i=n_i/a_i .
\]
Here $n_1 r^2-(n_2-n_0-n_1)r+n_0=0$, excluding $0,-1$ and giving $\sum d_i=0$. This recovers exactly one normalized matrix because the ratio $r$ fixes $a$ up to scaling.

Under \eqref{recip}, $n_{i+1}=n_i^p$, so the discriminant is rational. For the transformed normalized matrix take $t'_{i+1}=1/t_i^p$. Its factors satisfy $a'_{i+1}=\lambda d_i^p$ and $d'_{i+1}=\lambda^{-1}a_i^p$. Therefore the action on labels is $\omega\mapsto-\omega^p$. For nonzero discriminant both labels are fixed exactly in the nonsquare case. For zero there is just one. Two distinct normalized matrices span the space. Uniqueness of the expansion and fixedness force its coefficients to be rational, and rank two forces both to be nonzero.
\end{proof}

\pdfbookmark[2]{Lemma 4}{res4}
\begin{lemma}\label{three}
For three distinct $x_i\in H$, the three left factors $u(x_i)$ of $P(x_i)$ are independent, as are the three right factors $b(x_i)$. Hence every sum of those three matrices with nonzero coefficients has rank three.
\end{lemma}
\begin{proof}
Proportional left factors give identical ratios and hence identical columns. The same holds for right factors. If the left span has dimension two, \eqref{swap} gives dimension two for the right span as well. Each span is invariant under $z\mapsto J^2 z^{(p^2)}$ by applying \eqref{swap} twice. Its ordinary bilinear annihilator is invariant under the same map, since permutation preserves the dot product and powering preserves vanishing. A generator of this one-dimensional annihilator has no zero entry, since a zero would propagate around the cycle. Taking $w$ annihilating the left span and $v$ the right span places three distinct rank-one lines in $\mathcal L(v,w)$, contradicting Lemma~\ref{pencil}. Finally the sum factors as the left column matrix times an invertible diagonal matrix times the transposed right column matrix.
\end{proof}

\section{Counting with a distinguished coordinate}
Fix $y\ne0$, $x\in H$ and $P(x)=u b\tr$. For a variable $s$ write
\[
 M=M_y(s),\quad A=\adj M=s^2 I-sY+\adj Y,\quad Q=b\tr A u,
 \quad v=A u,\quad w=A\tr b .
\]
The adjugate identity follows by expanding the cofactors and using $\operatorname{tr}Y=0$. Define $D_x(s)=\Delta((v_i w_i)_i)$, with the dependence on $y$ suppressed. Then $\det M,Q,D_x$ have degrees $3,2,8$ with leading coefficients $1,3,-3$. All three polynomials have coefficients in $\F_p$. In fact, applying the entrywise Frobenius to coefficients with $s$ fixed, the adjugate respects the transpose and conjugation in $\Phi$. Thus \eqref{swap} gives \eqref{recip} for $w,v$ coefficientwise. This proves rationality for $D_x$. For $Q$ use $Q=\operatorname{tr}(A P)$ and invariance of trace under cyclic permutation and transpose.

\pdfbookmark[2]{Theorem 5}{res5}
\begin{theorem}\label{exact}
For every prime $p\ge5$, $x\in H$ and $y\ne0$ one has
\[
 A_{3,x}(y)=\#\{s\in\F_p:\det M\ne0,\ Q\ne0,\ \chi(D_x(s))=-1\},
 \qquad 3A_3(y)=\sum_{x\in H} A_{3,x}(y),
\]
where $\chi$ denotes the quadratic character with $\chi(0)=0$.
\end{theorem}
\begin{proof}
Any weight-three representation using $x$ lifts to a sum of three weighted $P$ matrices with $s$ equal to the sum of the coefficients. It is invertible by Lemma~\ref{three}. Let $c$ be the coefficient at $x$. Removing the term $cP(x)$ leaves rank two, since each pair of left and right factors is independent. The determinant formula
\[
 \det(M-cP(x))=\det M-c Q
\]
follows by multilinearity, as two replaced columns are dependent. Since the left side vanishes and $M$ is invertible, $Q\ne0$ and $c=\det M/Q$. Thus once $s$ is fixed we have no further choice for the coefficient of the distinguished column.

Conversely, for any $s$ with $Q$ and $\det M$ both nonzero, that value of $c$ gives $N=M-cP(x)$ of rank two. The rank can drop by at most one. Since $M A=(\det M)I$, the vectors $v,w$ are right and left null vectors of $N$. Both are nonzero, and \eqref{recip} propagates any zero entry through all three positions after two iterations. Thus Lemma~\ref{pencil} applies. If $N$ is a sum of two weighted distinct $P$ matrices, both summands annihilate $v$ on the right and $w$ on the left by independence of the two factors on each side. Hence both belong to the pencil. Conversely two fixed rank-one lines give the required decomposition by Lemmas~\ref{rankone} and \ref{pencil}. Neither new column can equal $x$, since otherwise $M$ would have rank at most two. Taking entry $01$ gives the syndrome. The decomposition is unique for this $x,s$, and each vector specifies its own $s$. Counting its three possible distinguished coordinates gives the second identity.
\end{proof}

\section{A uniform exceptional-set estimate}
To apply a character sum bound in $s$, we must control those $x$ for which $D_x$ is a square over the algebraic closure. The square root of a degree-eight square has degree four. After reversing the coefficients we can therefore use the fifth coefficient of a formal square root as a test. We show that as a function of $x$ this coefficient is represented by a nonzero Laurent polynomial with exponents between $-5p$ and $5p$.

\pdfbookmark[2]{Lemma 6}{res6}
\begin{lemma}\label{extreme}
For $p>7$, at most $10p$ elements $x$ of $H$ have $D_x$ a square over $\overline{\F}_p$.
\end{lemma}
\begin{proof}
First keep $u_0,u_1,u_2$ as independent invertible variables and take $b_i=1/u_i$. Write
\[
 B(z)=I-zY+z^2\adj Y,\quad
 m_i(z)=(B(z)u)_i(B(z)\tr b)_i,\quad
 f(z)=-\Delta(m(z))/3 .
\]
After specialization, $f(z)=z^8 D_x(1/z)/(-3)$ and $f(0)=1$. In the Laurent coefficient ring the unique formal square root with constant one is $1+\sum_{\ell\ge1}c_\ell z^\ell$. Its coefficients follow successively by dividing by two. If $D_x$ is a geometric square, the specialized root has degree at most four, so $c_5$ must vanish.

Every monomial in $m_i$ is a scalar times $z^a u_j/u_k$, and at $a=0$ only the constant one occurs. Hence each monomial of $c_5$ is a product of at most five ratios. This follows inductively from $2c_\ell=[z^\ell]f-\sum_{i=1}^{\ell-1}c_i c_{\ell-i}$. For distinct $j,k$, a product giving $(u_j/u_k)^5$ must use five copies of that precise ratio, each of cost one in $z$. In particular a term of order $z^a$ with $a\ge2$ in one $m_i$ still contributes at most one ratio. At order five its use would leave at most $1+(5-a)\le4$ ratios in total, excluding the extremal monomial. Thus for this coefficient it suffices to keep the constant and the linear term in $z u_j/u_k$ in each $m_i$.

The linear coefficient is $-Y_{kj}$ in both $m_k$ and $m_j$ and vanishes in the third component. Putting $T=Y_{kj}z u_j/u_k$ reduces the discriminant calculation to
\[
 \Delta(1-T,1-T,1)=-3+4T.
\]
The requested coefficient of $c_5$ is therefore
\[
 \binom{1/2}{5}(-4Y_{kj}/3)^5=\frac{7}{256}(-4Y_{kj}/3)^5\ne0 .
\]
Here $p>7$ and every off-diagonal entry of $Y$ is nonzero. One can check the numerical factor without a binomial expansion. Write $\sqrt{1-u}=\sum b_i u^i$ with $b_0=1$. Squaring gives $2b_1=-1$ and $2b_j=-\sum_{i=1}^{j-1}b_i b_{j-i}$ for $j\ge2$. The first five terms after the constant are
\[
 -1/2,\quad -1/8,\quad -1/16,\quad -5/128,\quad -7/256 .
\]
Substitute $u=4T/3$. The last numerator explains why this particular test excludes characteristic seven.

Finally set $u_i/u_j=P(x)_{ij}$. The six off-diagonal ratios have exponents $1,p,p-1,-1,-p,1-p$ in the cycle order of Section 3, using $p^2\equiv p-1$ and $p^3\equiv-1\pmod h$. Select these integer representatives before reducing any further powers. Only $u_2/u_1$ has exponent $p$. Consequently the Laurent expression specialized on $H$ has a representative supported in $[-5p,5p]$ whose $x^{5p}$ coefficient is the nonzero coefficient just computed for $(j,k)=(2,1)$. Equivalently take $u_0=1,u_1=x^{-1},u_2=x^{p-1}$ so all ratio identities hold as Laurent monomials. Multiplying by $x^{5p}$ gives a nonzero polynomial of degree $10p$. Its root bound proves the claim.
\end{proof}

\section{Uniform lists and simultaneous locks}
For a nonexceptional $x$, the Weil bound for multiplicative character sums \cite[Theorem 5.41]{LN} gives
\[
 \left|\sum_{s\in\F_p}\chi(D_x(s))\right|\le7\sqrt p .
\]
Indeed one may divide by the leading coefficient, which changes only the overall sign of the sum. The monic polynomial has at most eight distinct roots and is not a square. Subtract the at most eight zeros before halving the difference between the number of nonzeros and the character sum. Removing the at most five roots of $\det M$ and $Q$ now gives
\[
 \frac{p-18-7\sqrt p}{2}\le A_{3,x}(y)\le U_p.
\]
For all $x$ the exact formula gives $0\le A_{3,x}(y)\le p$. Thus, for $p\ge83$,
\[
 L_p\le A_3(y)\le (h U_p+10p^2)/3 .
\]
These bounds imply \eqref{uniform} with absolute constants. The number of weight-three vectors lost to $B$ is bounded by
\[
 \sum_{x\in B} A_{3,x}(y)\le\min\{b p,\ b U_p+10p^2\}.
\]
The exceptional set can depend on $y$. Each estimate holds for every $B$ and every nonzero $y$, so no simultaneous choice of exceptional sets is needed. Zero uses the empty update. This proves \eqref{del}. Since $L_p/p^3\to1/6$ and $hU_p/p^3\to1/2$, the second test gives the claimed fraction. For one lock, $L_p/p=(p-11+1/p)(p-18-7\sqrt p)/6$ increases for $p\ge83$ and is greater than three already at 83 (use $\sqrt{83}<9.12$). After finding one triple, lock its three positions. The first test in \eqref{del} gives another triple disjoint from it. The remaining primes are treated next.

\section{Finite verification for the remaining primes}\label{finite}
We give a reproducible computer-assisted proof for the twenty primes in Table~\ref{counts}. It uses only field arithmetic and constructive witnesses. It does not rely on the character estimate. The source \texttt{cover.cpp} and output \texttt{cover.csv} accompany the paper.

\paragraph{Reduction to classes.}
Set $Q_0=p^3$ and $S=\F_p^\times H$, so $|S|=(p-1)h$. Multiplication by $S$ permutes the columns up to a common coefficient change. Nonzero syndromes fall into
\[
 m=(p^6-1)/|S|=(p+1)(p^2+p+1)
\]
classes. Construct $\F_{Q_0}=\F_p[t]/(t^3-t-c)$ by testing the absence of roots and $K=\F_{Q_0}[\xi]$ with $\xi^2=D$ a nonsquare. Use the integer $a+pb+p^2d$ to index $a+bt+dt^2$ with least nonnegative digits. Choose $g=1+k\xi$ whose first $Q_0+1$ powers starting at one have different projective slopes over $\F_{Q_0}$. Denote the index of the slope of $z$ by $e(z)$ modulo $Q_0+1$. This gives a homomorphism with kernel $\F_{Q_0}^\times$. The program verifies that $\alpha=g^{(Q_0-1)(p+1)}$ has order $h$ and that the $h$ slopes of its powers are distinct.

The key of $z$ is the pair
\[
 \left([z^{Q_0+1}]\in\F_{Q_0}^\times/\F_p^\times,\
             e(z)\bmod (p+1)\right).
\]
Normalize the first factor by its first nonzero base-field digit. Both factors are invariant under $S$. If two keys agree, the quotient belongs to $\F_{Q_0}^\times H$ by the second factor. Write it as $r x$ with $x\in H$. By the first factor, $r^2\in\F_p^\times$. The degree of $r$ divides three and is at most two, so $r\in\F_p^\times$. Hence equality of keys is exact.

\paragraph{Witness test.}
For each candidate $z=1+a\alpha^i+b\alpha^j\ne0$ record at its key the three indices
\[
 -e(z),\quad e(\alpha^i)-e(z),\quad e(\alpha^j)-e(z)\pmod{Q_0+1}.
\]
For an actual target $y$ in that class, multiply by $y/z\in S$. Adding $e(y)$ to the recorded indices gives exactly the slopes of the resulting columns, which distinguish them within $H$. Repetitions may be combined or cancelled, so the recorded list can only overestimate the support. If the intersection of the lists at one key is empty, for every lock there is a witness avoiding it. The check requires every key to have been visited and every intersection to be empty.

The program enumerates candidates for $p\le11$. For the other primes a fixed integer generator supplies candidates until all intersections are empty. Only the search order is pseudorandom. Success is a deterministic test on the witnesses found, with no extrapolation from a sample of targets. The trial cap is $100m$ for the latter search. A failed search would give no conclusion.
\begin{table}[ht]
\caption{Finite checks. Every row had all $m$ keys visited and zero unresolved keys. Trials include repetitions and zero sums.}\label{counts}
\centering
\begin{tabular}{rrr@{\qquad}rrr}\toprule
$p$&$m$&Trials&$p$&$m$&Trials\\\midrule
5 & 186 & 7,056 & 41 & 72,366 & 1,067,529\\
7 & 456 & 66,564 & 43 & 83,292 & 1,240,748\\
11 & 1,596 & 1,232,100 & 47 & 108,336 & 1,602,458\\
13 & 2,562 & 33,140 & 53 & 154,602 & 2,143,640\\
17 & 5,526 & 55,070 & 59 & 212,460 & 3,922,041\\
19 & 7,620 & 121,508 & 61 & 234,546 & 3,529,566\\
23 & 13,272 & 174,879 & 67 & 309,876 & 4,664,412\\
29 & 26,130 & 378,512 & 71 & 368,136 & 5,164,895\\
31 & 31,776 & 412,484 & 73 & 399,822 & 6,175,152\\
37 & 53,466 & 716,632 & 79 & 505,680 & 7,971,633\\
\bottomrule\end{tabular}\end{table}

Table~\ref{counts} accounts for 2,591,706 classes. The empty-intersection test alone would not prove the assertion about disjoint supports. For instance three two-element subsets of a three-element set may intersect pairwise without a common element.

\paragraph{Second verification and disjoint pairs.}
The file \texttt{disjoint.cpp} shares the base field operations but replaces both the classification and the witness test. It uses $[z^h]\in K^\times/\F_p^\times$ as a key. Indeed equality of keys is equivalent to $(z/z')^{h(p-1)}=1$, precisely membership of the quotient in $S$. For the candidate above, store the three projective points over the \emph{base field}
\[
 [1/z],\quad [\alpha^i/z],\quad [\alpha^j/z].
\]
Multiplying these by a common target $y$ permutes projective points, and the resulting points label the physical columns. Two lists with no common point therefore give disjoint updates. The program compares each newly found list with earlier lists at that key until a disjoint pair has been found. It enumerates at 5 and 7, and uses a separate candidate sequence for larger primes. All $m$ keys passed for each of the same twenty primes, as recorded in \texttt{disjoint.csv}. This completes the finite part of Theorem~\ref{main}.

\paragraph{Separate check of the counting identity.}
The program \texttt{check\_lists.py} uses a different representation, $X^6=2+X+4X^2$, testing that multiplication by $X$ cycles through all nonzero elements in both small fields. It works in exponents and considers each nonzero class. On the enumeration side it fixes the first term to one by division and counts ordered triples on distinct columns. For one fixed target $y$ each normalized triple in its class scales uniquely to a triple summing to $y$, so the count is $6 A_3(y)$. On the matrix side one may divide the syndrome by $x$ and distinguish column one, since this permutes coordinates and preserves the sum of coefficients. The program compares the two counts using Theorem~\ref{exact}. For $p=5$ the range of $A_3(y)$ over the 186 classes was $2$ to $10$. For $p=7$ the range over the 456 classes was $4$ to $36$. Every comparison agreed. The separate program \texttt{check\_eleven.cpp} enumerates the same normalized triples at $p=11$ using $z^{h(p-1)}$ as the class key. Across all 1,596 nonzero classes the direct and matrix counts agreed, with range 84 to 158 and $A_3(1)=93$. The zero-syndrome counts at $p=5,7,11$ were $28,0,370$, respectively.

\section{Consequences for implementation}
\paragraph{An encoder without a full syndrome table.}
For $p\ge83$ under either bound in \eqref{del}, a nonzero syndrome has a surviving weight-three vector. Try $x\in H\setminus B$ and $s\in\F_p$. Skip zero determinants and zero $Q$. If $\chi(D_x(s))=-1$, take a square root in $\F_{p^2}$ and apply the two signs in the formula for $r$ in Lemma~\ref{pencil}. Recover $t_i=a_i/w_i$ for each sign. The entry $t_0/t_1$ gives each of the other columns. Skip any locked column. Solve the two independent matrix coefficients of $N$ using two entries giving a nonsingular minor, then return them together with $c$. This takes at most $ph$ tests and can terminate on the first success. The bound counts candidate tests, without assigning a hardware cost to arithmetic in $K$. In the finite range the witnesses of Section~\ref{finite} suffice. For a table, select one representative target of each nonzero class and store two disjoint patterns from Theorem~\ref{main}. Scale and rotate both by the unique multiplier in $S$ taking the representative to the requested syndrome. A single lock invalidates at most one pattern. In a model with fixed patterns per class and only this rescaling, two patterns per class are also necessary since any single nonempty pattern can be blocked. This gives exactly $2(p+1)(p^2+p+1)$ entries, including 372 at $p=5$. The controller need not minimize the weight on every request.

\pdfbookmark[2]{Corollary 7}{res7}
\begin{corollary}[Disjoint reads for arbitrary requests]\label{batch}
Fix $0<\beta<1/9$. For all sufficiently large primes there is a linear storage scheme for six $\F_p$ symbols on $h$ single-symbol servers that serves any list of at most $\lfloor\beta h\rfloor$ linear requests, including repetitions. A read set is selected from the request and the previous allocations before its stored values are read. Each request uses at most three servers and the sets of servers are pairwise disjoint. The assignments can be made in the order the requests arrive.
\end{corollary}
\begin{proof}
Identify $K$ with $\F_p^6$ in the chosen basis. For a data vector $d$ let server $x$ hold $d\tr x$. To answer $d\tr y$, express $y$ as a linear combination of at most three available columns and return the same linear combination of their stored symbols. After $j$ requests lock the at most $3j$ servers already used. Theorem~\ref{main} applies with $\eta=3\beta<1/3$, including when earlier requests were chosen adaptively. A zero request consumes no server.
\end{proof}
This is the functional batch model of \cite{ZYE} with a bound on the number of servers read per request. It uses the check matrix as a generator for storage, interchanging the roles of the code and its dual. The dimension stays fixed at six. The statement makes no claim of optimal storage rate or of minimal hardware latency.

\paragraph{Random writes and networks.}
Choose three distinct columns uniformly without replacement and choose their increments independently and uniformly from $\F_p^\times$. With $T=\binom h3(p-1)^3$, the endpoint probabilities are $A_3(y)/T$. Since $T=p^9(1+O(1/p))/6$, at every nonzero endpoint the ratio to $p^{-6}$ is $1+O(p^{-1/2})$. The zero ratio is bounded by Section 2. Summing the absolute deviations shows total variation distance $O(p^{-1/2})$ from uniform. This concerns one three-step experiment without replacement.

In the additive Cayley graph on $K$ allow steps $a x$ with $x\in H\setminus B$ and $a\in\F_p^\times$. Its diameter is exactly three under the hypotheses of Theorem~\ref{main}, by combining steps on repeated columns and applying the radius bounds. A lock removes an entire direction at every vertex. No claim about individual switch failures, congestion or simultaneous traffic follows from diameter alone.

\paragraph{The size constraint in additive bases.}
With all directions available the step set $S$ has size asymptotic to $p^3$. If $R(y)$ counts ordered triples of its elements with sum $y$, Cauchy--Schwarz gives
$\sum_y R(y)^2\ge |S|^6/p^6\sim p^{12}$.
Thus this covering uses far too many choices for a bounded normalized second moment on a group of size $p^6$. The corresponding order-three basis problem would require size $O(p^2)$. Removing a fixed fraction below one third still leaves the same exponent.

\section{Online requests with disjoint triples}\label{onlinesec}

The union bound used for Corollary~\ref{batch} allows the previously read coordinates to form an arbitrary forbidden set. A scheduler can choose which coordinates it consumes. We exploit this freedom by tracking the available pairs that could complete a read through each server.

\paragraph{The order of play.}
At the beginning of a batch every server is free. At round $j$ the requester sees the assignments in rounds $1,\ldots,j-1$ and names one linear form. The scheduler must return a recovery set immediately and retire its servers for the rest of the batch. A guarantee for a list revealed in advance would allow the scheduler to revise its first choice. That operation is unavailable here.

For example, at $p=5$ the matrix has 21 columns. Two disjoint representations of each individual form ensure survival after one lock. Nevertheless, a first answer can retire several servers at once. Section 13 shows that this small scheme guarantees only one adaptive request. The limit below concerns increasing primes.

\pdfbookmark[2]{Theorem 8}{res8}
\begin{theorem}[Online functional batches]\label{online}
Let $b_p$ be the largest number of requests that the storage scheme of Corollary~\ref{batch} can always answer online with disjoint read sets of size at most three. Requests may repeat and may depend on all previous assignments. Then
\[
 b_p\le \lfloor h/3\rfloor,\qquad \lim_{p\to\infty} b_p/h=1/3 .
\]
In fact the upper bound holds for any linear storage of six symbols on $h$ single-symbol servers over $\F_p$.
\end{theorem}

\begin{proof}[Proof of the upper bound]
The counting argument of Section 2 applies to arbitrary lists of $h$ vectors. Choose a vector outside the span of every pair and request that same linear form every time. Even an arbitrary decoding function of two fixed linear measurements cannot recover it, since some vector in their common kernel changes the requested value. Thus each request needs at least three servers.
\end{proof}

\subsection{A bound on pairs in a recovery list}
\pdfbookmark[2]{Lemma 9}{res9}
\begin{lemma}\label{plane}
Every three-dimensional $\F_p$-linear subspace of $K$ contains at most four members of $H$.
\end{lemma}
\begin{proof}
Projectivize the subspace and extend scalars to $\overline{\F}_p$. In a basis $v_1,v_2,v_3$ of the subspace the six embedding coordinates restrict to the linear forms
\[
 \ell_i(T)=\sum_{j=1}^3 v_j^{p^i} T_j,\qquad 0\le i\le5.
\]
These span the space of linear forms. Indeed the six embeddings identify the scalar extension of $K$ with a product of six copies of the algebraic closure, by separability. Coefficient Frobenius permutes the forms cyclically. All the points under consideration satisfy
\[
 P_0=P_1=P_2,\qquad P_i=\ell_i\ell_{i+3},
\]
by $x^{1+p^3}=1$ on $H$. The points are distinct by Section 2.

\noindent\textit{Planes with three collinear columns.}
By Section 2 the three columns lie in a common coset of $H\cap\F_{p^2}^\times$ of size three. Multiply the subspace by the inverse of one column. It now contains $\F_{p^2}$ and has the form $\F_{p^2}+\F_p y$ if there is a further column $y$. For $z=a+by\in H$, with $a\in\F_{p^2}$ and $b\in\F_p$, the equation $zz^{p^3}=1$ gives
\[
 b a^p y^2+(a^{p+1}+b^2-1)y+ab=0.
\]
Since $y$ has degree three over $\F_{p^2}$, we have $ab=0$. The case $b=0$ gives just the original three columns, while $a=0$ gives only $y$ by projective distinctness.

\noindent\textit{Planes without a collinear triple.}
At least one difference $P_i-P_j$ is nonzero. Otherwise unique factorization places the six forms in at most two proportionality classes. If a nonzero difference factors into two lines, there are at most four points, since even over the algebraic closure any line through two rational points is defined over the base field. If two nonproportional differences exist and one defines a geometrically irreducible conic, B\'ezout gives at most four points.

It remains to exclude the case in which all nonzero differences define the same irreducible conic $C$. Coefficient Frobenius preserves $C$ since it permutes the differences up to sign. Over the algebraic closure let $D_i$ be the degree-two zero divisor cut on $C$ by $\ell_i$. Each is defined since the irreducible conic is contained in no line. On $C$ the opposite products coincide, so
\[
 D_i+D_{i+3}=D\qquad (i\bmod 6)
\]
for a common effective divisor of degree four. Frobenius takes $D_i$ to $D_{i+1}$ and permutes the at most four points of the support of $D$. Its order on that support belongs to $\{1,2,3,4\}$. If it is three, $D_i=D_{i+3}$ for every $i$, whence all six divisors equal $D/2$. Otherwise the sequence of divisors has period dividing both four and six, hence at most two. Equal divisors give proportional forms, since their ratio on the smooth projective conic is constant and no nonzero linear form vanishes identically there. Either case contradicts the dimension three of the span.
\end{proof}

For $y\ne0$ define a triple system $\mathcal T_y$ on $H$ by retaining the supports of the weight-three words for $y$ whose columns are linearly independent. Such a support determines its coefficients uniquely. A dependent support is a coset of the three cube roots of unity as in Section 2. Its span is $x\F_{p^2}$. Two such spans meeting away from zero coincide and the columns in that span form just one coset. Thus for fixed $y\ne0$ at most one dependent support is discarded, with at most $p$ coefficient choices by rank two.

Write $d_y(x)$ for the degree of a vertex in $\mathcal T_y$. By Section 7 and the preceding deletion, uniformly in $y$,
\begin{equation}\label{regular}
 \max_x d_y(x)\le p,\qquad
 \sum_{x\in H}|d_y(x)-p/2|=O(h\sqrt p+p^2).
\end{equation}
Here the exceptional $10p$ columns cost at most $10p^2$ in total and the discarded support costs at most $3p$. No pair $x,z$ occurs together in more than two edges. If $y$ lies in their span there is no independent completion with nonzero third coefficient. Otherwise any completion lies in $\langle x,z,y\rangle$, which already contains $x,z$, so Lemma~\ref{plane} applies.

An independent finite check in \texttt{plane\_check.py} uses multiplication by a column inverse to place one member at $1$. For $p=5,7,11,13,17,19$, respectively, the numbers of independent triples through $1$ spanning a plane with a fourth column were $54,36,576,648,2142,2412$. No such triple spanned a plane with five columns. These counts are per generating triple, with no division by the number of generators of a plane.

\subsection{A deterministic selection lemma}
A triple system is a collection of three-element subsets of a common vertex set. The codegree of a pair counts the triples containing both vertices. A request names one triple system. The response chooses any one of its surviving triples and removes its vertices from every system. The requested system can change after each choice. For comparison, the matching and edge-colouring results in \cite{PS,EGJ} concern a fixed hypergraph. A full rainbow matching selects one edge of each prescribed colour \cite{GRWW}. In our setting future requests may be chosen after seeing the actual edges selected so far.

\pdfbookmark[2]{Lemma 10}{res10}
\begin{lemma}[Online selection]\label{select}
Let a known family of at most $n^a$ triple systems on $n$ vertices have maximum degree at most $C d$ and pair codegrees at most $g\ge1$, with $a,C$ fixed. Suppose $g\log n=o(d)$ and
\[
 \max_F\sum_x |\deg_F(x)-d|=o(nd).
\]
For any fixed $0<\epsilon<1$ and all sufficiently large $n$, a deterministic strategy selects a previously untouched triple from each of $\lfloor(1-\epsilon)n/3\rfloor$ successive requests for members of the family. The strategy uses only the present and past requests.
\end{lemma}

\begin{proof}
The guiding estimate is that if a fraction $u$ of vertices remains, a pair should survive at rate $u^2$. We compare each step with a uniform trial in the requested system. Two weights track the cumulative deviations above and below these trial means. Their total can always be kept from increasing. The comparison controls the aggregate degree error, which in turn keeps the trial distribution sufficiently balanced for the next step.

\noindent\textit{Step 1. What to track.}
After $t$ choices let $U$ be the unused set, $l=|U|=n-3t$, $u=l/n$ and $b_t=d u^2$. For every $F$ and every vertex $x$, even a used one, set
\[
 q_{F,x}(t)=\#\{\{z,w\}\subset U:\{x,z,w\}\in F\},
 \qquad E_t=\max_F\sum_x|q_{F,x}(t)-b_t|.
\]
Keeping the pairs at used vertices avoids a jump of order $d$ when their centre is selected. We work up to the first time $E_t>\epsilon^3nd/2$, or the requested horizon, whichever comes first. The initial error is $o(nd)$. Before stopping, a requested system $G$ has $M$ available triples, where
\[
 3M=\sum_{z\in U}q_{G,z}(t)\ge l b_t-E_t\ge\epsilon^3nd/2 .
\]
All implicit constants below may depend on $C,a,\epsilon$.

\noindent\textit{Step 2. Bounding the average loss.}
Use a uniform trial triple $R$ among these $M$ choices only to define averages. For $z\in U$ put $\pi_z=\Pr(z\in R)=q_{G,z}/M$. Then $\max\pi_z=O(1/n)$ and
\begin{equation}\label{marg}
 \sum_{z\in U}|\pi_z-3/l|
 \le \frac{\sum_{z\in U}|q_{G,z}-b_t|+|l b_t-3M|}{M}
 \le 2E_t/M .
\end{equation}
For a monitored pair $(F,x)$ let $L_x$ denote the drop in $q_{F,x}$ and $\mu_x$ its trial mean, suppressing $F$. The drop counts pairs hit by $R$, so $0\le L_x\le3g$ and $\mu_x\le 2Cd\max\pi_z=O(d/n)$. For every $F$ we claim
\begin{equation}\label{drift}
 \sum_x|\mu_x-6q_{F,x}/l|=O(E_t/n+g).
\end{equation}
Indeed a pair $\{z,w\}$ is hit with probability $\pi_z+\pi_w-\Pr(z,w\in R)$. Summing the two marginal errors over the monitored pairs at all centres costs at most $2Cd\sum_z|\pi_z-3/l|$, since each triple through $z$ contributes for two other centres. For any realized $R$ its three inner pairs have at most $3g$ centres in total. Averaging gives the bound on the subtracted joint probabilities. This proves \eqref{drift}.

\noindent\textit{Step 3. Choosing the actual triple.}
Set $\lambda=\sqrt{(\log n)/(gd)}$, so $3g\lambda\le1/2$ eventually. Start two weights of value one at each $(F,x)$. For a candidate $R$, multiply their current values respectively by
\[
 1+\lambda(L_x-\mu_x),\qquad 1-\lambda(L_x-\mu_x).
\]
For example, if the drops at one centre are $0,1,1$ over three equally likely candidates, its mean is $2/3$. The increments in the positive multiplier are $-2\lambda/3,\lambda/3,\lambda/3$. Their sum vanishes. In general each multiplier averages to one. By linearity, the average total of all updated weights equals the old total, even though a single choice simultaneously affects every centre. Scan candidates in a fixed order and take the first whose updated total does not exceed the current total. Thus every weight stays positive and at most $2n^{a+1}$. A dyadic $\lambda$ between half the displayed value and that value works equally well.

For each weight and every prefix through the stopping time, the actual drops telescope to at most $Cd$ and the means sum to $O(d)$ by the per-step bound. Hence
\[
 \sum_{i<t}(L_x(i)-\mu_x(i))^2
 \le 3g\sum_{i<t}(L_x(i)+\mu_x(i))=O(gd).
\]
Taking logarithms for both signs and using $\log(1+v)\ge v-v^2$ for $|v|\le1/2$ shows simultaneously that
\begin{equation}\label{noise}
 \left|\sum_{i<t}(L_x(i)-\mu_x(i))\right|
 =O((\log n)/\lambda+\lambda gd)=O(\sqrt{gd\log n}).
\end{equation}
This is a bound on every prefix of the actual play. No probability law on future requests is involved.

\noindent\textit{Step 4. Excluding a first crossing.}
Since $b_i-b_{i+1}=6b_i/(n-3i)-9d/n^2$, summing the identity $q(t)=q(0)-\sum_{i<t} L(i)$, then applying \eqref{noise} at all $n$ centres and \eqref{drift} at each step, gives
\[
 E_t\le E_0+O\big(n\sqrt{gd\log n}+ng+d\big)
       +\frac{C_1}{n}\sum_{i<t}E_i .
\]
In detail, replacing $6q/(n-3i)$ by $6b_i/(n-3i)$ costs at most $6E_i/(\epsilon n)$ per step, and the quadratic correction costs $9d/n$ per step after summing over centres. The terms outside the sum are bounded by some $B=o(nd)$. Let $t_*$ be the first crossing, if one occurs before or at the horizon. Every trial used to estimate $E_{t_*}$ starts at an index $i<t_*$. Thus the available-triple lower bound is needed only at states that still satisfy the invariant. For $t\le t_*$ induction gives
\[
 E_t\le B+\frac{C_1 B}{n}\sum_{i=0}^{t-1}(1+C_1/n)^i
     =B(1+C_1/n)^t\le B e^{C_1}.
\]
At $t=t_*$ this is $o(nd)$, strictly below $\epsilon^3 nd/2$ for large $n$. This excludes such a crossing for large $n$ and completes the strategy.
\end{proof}

\paragraph{A finite stopping test.}
For a concrete instance take $T=\lfloor(1-\epsilon)n/3\rfloor$ and any $\lambda>0$ with $3g\lambda\le1/2$. Put
\[
 V=3gd(C+4C^2/\epsilon^3),\qquad
 W=\frac{\log(2n^{a+1})}{\lambda}+\lambda V,
\]
\[
 A=24C/\epsilon^3+6/\epsilon,\qquad B=E_0+nW+ng+3d.
\]
Then a sufficient test for the strategy to last $T$ requests is
\[
 B(1+A/n)^T<\epsilon^3nd/2.
\]
To verify this, use $M\ge \epsilon^3nd/6$ to get $\max\pi_z\le6C/(\epsilon^3n)$. Thus for each monitor the means over at most $n/3$ steps total at most $4C^2d/\epsilon^3$. The squared deviations in Step 3 sum to at most $V$, so each absolute cumulative deviation is at most $W$. By \eqref{marg} the drift error in \eqref{drift} is at most $24CE_t/(\epsilon^3 n)+3g$. Summing the last term and the quadratic correction in Step 4 costs at most $ng+3d$. This gives $E_t\le B+(A/n)\sum_{i<t}E_i$ through a putative first crossing. Induction gives the stated test. It is sufficient only. On smaller instances the same scan may succeed even when the test fails.

\begin{proof}[Completion of Theorem~\ref{online}]
Use Lemma~\ref{select} with $n=h$, $d=p/2$, $C=2$, $g=2$ and the $p^6-1$ systems $\mathcal T_y$. Their number is polynomial in $h$, and \eqref{regular} gives the required initial error. A zero request uses no server. For every other request the selected triple supplies the three coefficients by solving a linear system. Taking any fixed $\epsilon>0$ proves the limit.
\end{proof}

\paragraph{A useful variant.}
The argument only requires that all individual weights remain polynomially bounded in $n$ at every prefix. In that case the logarithmic term in \eqref{noise} still has size $O(\log n)$ before division by $\lambda$. The same first-crossing proof still gives $M\ge \epsilon^3 nd/6$ at every step. In particular another nonnegative objective may be added to the total of the weights if its initial value is polynomial in $n$ and its next trial mean never exceeds its present value. This permits auxiliary costs to influence the choice.

\paragraph{Computation.}
The selection rule can enumerate the systems and evaluate the weights exactly with a dyadic choice of $\lambda$. This is a large computation. It establishes an asymptotic guarantee for a noiseless model with disjoint reads and no additional locks. It supplies neither a practical latency estimate nor a guarantee of $\lfloor h/3\rfloor$ requests at any particular prime.

\section{A five-level register and the cost of a lock}
We now specialize to $p=5$ and compare the subgroup of order $21$ with a larger family of matrices. Write $\mathsf H$ for an arbitrary check matrix in this comparison.

Consider a register of 21 individually addressable symbols in $\mathbb F_5$. Its logical state is $\mathsf H x\in\mathbb F_5^6$ for a fixed matrix $\mathsf H$. Suppose that one physical symbol may be readable but temporarily unavailable for writing. Given the current state $x$, the desired message $m$ and the locked position $f$, a controller must solve
\[
 \mathsf H e=s=m-\mathsf H x,\qquad |\operatorname{supp}e|\le3,\qquad e_f=0.
\]
Here $f=0$ denotes no lock, with the last constraint omitted. The new word is $x+e$. A reader only needs $\mathsf H$. For example, a desired change of $3h_2+2h_{18}$ normally uses positions 2 and 18. A lock at 2 calls for a different decomposition of the same syndrome. Section 14 exhibits both alternatives at this address. The update cost is the number of symbols changed. We allow arbitrary transitions between levels, and the encoder knows the present word and lock. The model does not include asymmetric transitions, read errors or an unknown failed write.

We ask three finite design questions. Which unions of three multiplicative orbits of length seven survive one arbitrary lock? What is the minimum catalog of updates when both weight and fault location matter? What happens if two positions are unavailable? We give executable finite certificates, including an independent traversal for the distance results. The length, alphabet and symmetry restriction are fixed throughout the search. There is no claim of a length record or optimality among all quinary matrices.

\subsection{Supports and the cost of a lock}
Let $\mathsf H$ have $n$ nonzero, projectively distinct columns $h_i$. For syndrome $s$ and budget $r$ let $\mathcal L(s)$ be the list of vectors $e$ of weight at most $r$ with $\mathsf H e=s$. Denote its family of supports by $\mathcal S(s)$, ignoring multiplicity. A transversal of a family is a set meeting every member. Write $\tau(s)$ for the minimum transversal size, with value zero for an empty family and infinity if an empty support is present.

\pdfbookmark[2]{Theorem 11}{res11}
\begin{theorem}\label{criterion}
Every syndrome is writable with at most $r$ changes after locking any $b$ positions, $0\le b\le n$, if and only if $\min_s\tau(s)>b$. For a single lock it suffices and is necessary that every list be nonempty and that the intersection of the supports in each list be empty.
\end{theorem}
\begin{proof}
For fixed $s$ a lock set defeats all updates precisely when it meets every support. A transversal of size less than $b$ can be enlarged to one of size $b$. A one-element transversal is exactly a coordinate in the intersection. The zero syndrome always admits the zero update.
\end{proof}

The same criterion is expressed by deleting the locked columns of $\mathsf H$ and asking for full row rank and covering radius at most $r$ in the remaining matrix. At the code level this operation shortens the kernel at the locked positions, since the deleted error coordinates must be zero. For a fixed weight budget the support intersection can be computed during list generation with one bit mask per syndrome.

\paragraph{Minimum-weight catalogs.}
Let $d_f(s)$ be the least feasible weight with lock $f$, and let $\mathcal G_f(s)$ be the list of all patterns attaining it. To select a table for syndrome $s$, choose a subset of $\mathcal L(s)$ of minimum size meeting every $\mathcal G_f(s)$, $0\le f\le n$. Sorting the chosen patterns by weight and returning the first one avoiding the lock is then optimal for each state. Conversely, any table that only selects one of its stored patterns must contain a member of every such set. Thus a finite set-cover problem computes the exact number of required entries for this lookup architecture.

For one lock, if coverage is possible then at most $r+1$ patterns suffice, including for minimum-weight operation. Store a nominal leader, and for each position in its support store one shortest alternative avoiding that position. Every other lock is harmless to the original leader. This observation keeps the subset search small. It does not assert that two disjoint shortest supports always exist.

\section{The multiplicative design family}
Use the power basis of
\[
 K=\mathbb F_5[X]/(X^6+X+2),\qquad g=2+2X.
\]
Vectors in printed examples are in ascending powers of $X$. The verification multiplies successively by $g$ and checks that the first 15,624 powers are distinct and nonzero and return to one. This certifies both the field and the generator, because every nonzero residue is a unit. Projective columns are indexed by powers modulo $3906=(5^6-1)/4$, since the scalar subgroup of order four is generated by $g^{3906}$.

The subgroup generated projectively by $g^{558}$ has order seven. Its 558 orbits are indexed by residues modulo 558. Choose three different orbit indices $J$. The corresponding 21 columns are represented by
\[
 \{g^{a+558i}: a\in J,\ 0\le i<7\}.
\]
Two descriptions are identified here when their indices differ by $a\mapsto5^j a+b\bmod 558$. These operations are induced by field conjugation and multiplication by a nonzero element. A change of projective representative scales the corresponding error coefficient inversely. All these operations preserve distances, list sizes and lock feasibility. The equivalence is deliberately restricted. Further projective equivalences are possible.

\pdfbookmark[2]{Theorem 12}{res12}
\begin{theorem}[Finite classification]\label{class}
Of the $28\,801\,356$ three-element choices of $J$, there are 8,761 classes under the indicated equivalence. Exactly 3,351 classes cover all syndromes within three changes, and 45 of these have at least two patterns for each nonzero syndrome. Exactly one class survives every single lock. Its representative is
\[
 J=\{0,186,372\}.
\]
The associated kernel is a cyclic $[21,15,3]_5$ code of covering radius three in a suitable choice and order of the columns.
\end{theorem}
\begin{proof}
We specify the exhaustive finite part of the proof. After translating one index to zero, enumerate the $\binom{557}{2}=154846$ pairs $0<a<b<558$. For each triple translate each of its three elements to zero in turn and multiply by each of $5^j$ for $0\le j<6$. Reduce modulo 558 and sort the two nonzero entries. Retain only the lexicographically first pair among the results. This is exhaustive since $5^6=1$ modulo 558 and every equivalence taking the triple to a triple through zero occurs in this list. The numbers of distinct normalized pairs per class are
\begin{center}
\begin{tabular}{lrrrrr}\toprule
Pairs per class&1&3&6&9&18\\\midrule
Classes&1&11&11&282&8456\\\bottomrule
\end{tabular}
\end{center}
Their weighted sum is 154,846.

For each representative initialize a counter and a full 21-bit mask at every projective syndrome. Enumerate $j=1,2,3$, each increasing $j$-tuple of positions, and every assignment of nonzero coefficients with the first equal to one. This takes
\[
 21+4\binom{21}{2}+16\binom{21}{3}=22141
\]
iterations. Compute the syndrome by field addition. For a nonzero result use its power index modulo 3906 as the bin. Increment the counter and intersect the mask with the support. For each nonzero syndrome every scalar orbit of errors in its bin contains exactly one error with that syndrome. The zero bin instead has one zero error and four errors for every normalized hit.

A zero counter identifies a missed nonzero syndrome. A positive counter with a nonempty final mask identifies a vulnerable syndrome by Theorem~\ref{criterion}. The counts and unique surviving row above are the results of \texttt{orbit.cpp}. The second implementation \texttt{validate.py} fixes the last coefficient to one, evaluates packed polynomial sums and compares the statistics for every row. It also removes the normalized pairs of each class from the entire set of pairs, checking disjointness and exhaustion. The file \texttt{orbits.csv} supplies the intermediate counts.

In the surviving row take $h_i=\alpha^{i-1}$, $1\le i\le21$, with $\alpha=g^{744}$ of order 21. Modulo 3906 these exponents run through the same projective columns because $\gcd(744,3906)=186$. Multiplication by $\alpha$ shifts the columns cyclically. Full coverage implies rank six. The distinct projective columns exclude weights one and two in the kernel, and $1+\alpha^7+\alpha^{14}=0$ gives weight three. The sphere of radius two has size $1+84+3360<15625$, so the covering radius is exactly three.
\end{proof}

\section{What the list sizes conceal}
For a covered matrix let $V$ count nonzero syndromes made unreachable by at least one single lock. Let $L_{\min}^+$ and $L_{\max}^+$ be the extremes of $|\mathcal L(s)|$ for $s\ne0$. The following rows give different design choices. The second row minimizes $V$ among the other covered classes. The third attains the smallest maximum list size including zero among covered classes.
\begin{center}
\begin{tabular}{lrrrrr}\toprule
Orbit indices&$L_{\min}^+$&$L_{\max}^+$&$|\mathcal L(0)|$&$V$&$\sum_s|\mathcal L(s)|^2$\\\midrule
$0,186,372$&2&10&29&0&556249\\
$0,28,389$&2&12&1&28&548381\\
$0,13,507$&1&10&1&84&546141\\\bottomrule
\end{tabular}
\end{center}
For the first design, the seven disjoint translates of the support $\{1,8,15\}$ give 28 nonzero weight-three words, exhausting the zero-bin count. The worst list size of 29 thus occurs at a syndrome whose best update costs zero. A controller that needs one valid update can discard the other 28. The second design illustrates the problem with counting alternatives alone. Some of its nontrivial lists have a common mandatory coordinate.

\pdfbookmark[2]{Theorem 13}{res13}
\begin{theorem}\label{failure}
For the cyclic design the distribution of minimum update sizes is as follows, including the zero syndrome.
\begin{center}
\begin{tabular}{lrrrrr}\toprule
Case&0&1&2&3&4\\\midrule
Cyclic, no lock&1&84&3108&12432&0\\
Cyclic, one lock&1&80&2824&12720&0\\
Three coordinate planes, no lock&1&72&1728&13824&0\\
Three coordinate planes, one lock&1&68&1540&11712&2304\\\bottomrule
\end{tabular}
\end{center}
Every two locks in the cyclic design require a fourth change for some syndromes. For cyclic separations one through ten the exact counts requiring four are respectively
\[
 64,\ 40,\ 36,\ 64,\ 64,\ 36,\ 116,\ 40,\ 36,\ 40 .
\]
\end{theorem}
\begin{proof}
The coordinate comparison uses all six projective columns of each of three complementary two-dimensional spaces. Each intact plane contributes distance polynomial $1+24z$. After one lock its factor becomes $1+20z+4z^2$, since the four excluded vectors can each be made with two remaining directions. Multiplication gives the last two rows.

For the cyclic matrix, the program \texttt{audit.py} starts with zero reachable and iterates the rule of adding zero or any scalar multiple of an allowed column. The first step reaching a syndrome is its minimum weight, since repeated use of one position can be combined. Four steps reach every syndrome in each case tested. Cyclic shifts reduce a single lock to position one and an unordered pair to one of ten cyclic separations. This gives the displayed counts. In particular any single lock raises the mean under a uniform syndrome from $43596/15625$ to $43888/15625$, an increase of $0.018688$ writes.
\end{proof}

\pdfbookmark[2]{Corollary 14}{res14}
\begin{corollary}
For the 21-server scheme one has $b_5=1$, although every individual nonzero request admits two disjoint representations.
\end{corollary}
\begin{proof}
Request a form requiring three servers, which exists by the first row of Theorem~\ref{failure}. Whatever triple is allocated, take two of those servers. The two-lock computation gives a second form outside the span of every available triple even if only that pair is forbidden. The first request alone is always served by Theorem~\ref{main}.
\end{proof}

\section{Two controllers and an exact storage tradeoff}
The multiplicative group generated by $\alpha$ and the four scalars has order 84. It acts freely by multiplication on nonzero syndromes. Thus there are 186 nonzero orbits. Use the lexicographically least vector in each orbit as its address. Multiplication by $a\alpha^j$ rotates the support by $j$ and scales all coefficients by $a$. A lock rotates by the same index shift. Consequently a table at one address handles the whole orbit.

\pdfbookmark[2]{Theorem 15}{res15}
\begin{theorem}\label{catalog}
In an architecture with an independent list of explicit patterns at each of the 186 addresses, 372 patterns are necessary and sufficient to guarantee at most three changes with any one lock. Exactly 379 patterns are necessary and sufficient to return a minimum-weight update in every nominal and single-lock state.
\end{theorem}
\begin{proof}
One nonempty pattern can be blocked, so at least two patterns are needed at each address. For feasibility \texttt{controller.py} finds two disjoint supports at every address. The weight pairs, taking a pair lexicographically minimal in its two ordered weights, are $(1,2)$ once, $(2,3)$ at 31 addresses and $(3,3)$ at 154 addresses. Disjointness gives a feasible fallback.

For minimum weight, form all 22 sets $\mathcal G_f$ at each address. Enumerate subsets in increasing cardinality through four, stopping at the first meeting every set. There are at most ten candidates per address. The counts of addresses by nominal distance and minimum table size are
\begin{center}
\begin{tabular}{lrrr}\toprule
Nominal weight&1&2&3\\\midrule
Two patterns&1&30&148\\
Three patterns&0&7&0\\\bottomrule
\end{tabular}
\end{center}
Exhaustion of smaller subsets gives the lower bound and the selected patterns give the upper bound $179\cdot2+7\cdot3=379$. The verifier also applies both tables to each of the $15624\cdot22$ nonzero syndrome and lock combinations and checks the required cost. Zero uses an implicit empty update.
\end{proof}

\paragraph{Example.}
At address $000130$ the optimal catalog contains
\[
 \{(2,3),(18,2)\},\quad
 \{(2,3),(4,3),(11,3)\},\quad
 \{(9,2),(16,2),(18,2)\}.
\]
An entry is a one-based position and its additive increment. The first pattern is used by default. Locking position two selects the third, and locking position eighteen selects the second. The last two patterns alone form a disjoint pair but cost an extra change when neither position is locked.

\paragraph{Implementation budget.}
A nonzero update atom has 84 possibilities. Reserve a zero sentinel and encode each atom in seven bits. At three atoms per entry, the optimal catalog needs $379\cdot21=7959$ bits, or 995 bytes when packed contiguously. A 186-bit flag vector marks the three-entry addresses. Directory offsets can be computed from prefix population counts. The file \texttt{lookup.bin} stores the explicit patterns in 995 bytes, the flags in 24 bytes and the sorted 14-bit keys in 326 bytes, for 1,345 bytes total. With one key for each of 15,624 nonzero syndromes a direct three-entry layout at 63 bits per syndrome would use 123,039 bytes even with implicit addresses. This is a comparison to a simple fixed-width layout. Neither size includes instructions or temporary storage.

For a nonzero input, \texttt{packed.py} minimizes the six-digit base-five key over 84 transforms $a\alpha^j$. It locates that key by binary search and counts preceding flags to find the first pattern. It reverses the rotation by $j$, multiplies the coefficients by $a^{-1}$, and discards a pattern if it touches the locked position. A second direct enumeration verifies the minimum weight and the syndrome of the resulting write in all 343,750 cases, including the zero syndrome. A hardware design can trade this arithmetic for an address lookup. No timing or endurance measurements are assumed.

The result concerns minimum changes in an ideal five-level register. It provides no correction guarantee for three channel errors. The code's minimum distance permits unique correction of one arbitrary symbol error. For systems with a hard three-write limit the two-lock counts quantify the exact failure of that guarantee under the stated fault model.

\section*{Reproducibility and formal checks}
The finite tests in Section 8 use two class keys. The search over orbit triples in Section 12 and the lookup checks in Section 14 have separate programs. In addition, the Lean 4 file \texttt{Five.lean} checks a witness pair for each of the 15,625 base-five syndrome encodings using the explicit 21 columns in \texttt{columns.csv}. Each candidate consists of at most three nonzero increments at distinct positions. The kernel checks that the two sums equal the target coordinatewise modulo five and the supports are disjoint. The theorem \texttt{Five.oneLock} derives avoidance of any specified position. The file \texttt{Columns.lean} checks successive multiplication in the chosen polynomial coordinates and excludes all $85^2$ padded pairs for syndrome $X$. Together these checks give radius three for the explicit matrix, using the elementary correspondence between padded words and writes. It does not establish minimum catalog size, the classification or the asymptotic results.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.


\begin{thebibliography}{onlineprior}
\bibitem{full} I. Barouch Essayag and A. L. Zabokritskiy, \href{https://doi.org/10.48550/arXiv.2611.34382}{The functional batch conjecture and its extension to all finite fields}, arXiv:2611.34382 (2026).
\bibitem{onlineprior} B. D\"uzg\"un, H. D. L. Hollmann, A.-E. Riet, V. Skachek and V. Taranchuk, \href{https://doi.org/10.48550/arXiv.2605.09748}{Recovery models for linear batch codes}, arXiv:2605.09748 (2026).
\bibitem{OHRS} K. Oksner, H. D. L. Hollmann, A.-E. Riet and V. Skachek, \href{https://doi.org/10.48550/arXiv.2601.12302}{On the minimum length of functional batch codes with small recovery sets}, arXiv:2601.12302 (2026).
\bibitem{DMP} A. A. Davydov, S. Marcugini and F. Pambianco, \href{https://arxiv.org/abs/1808.09301}{New covering codes of radius $R$, codimension $tR$ and $tR+R/2$, and saturating sets in projective spaces}, arXiv:1808.09301. \href{https://doi.org/10.1007/s10623-019-00649-2}{journal DOI}.
\bibitem{EGJ} S. Ehard, S. Glock and F. Joos, \href{https://doi.org/10.1017/S0963548320000280}{Pseudorandom hypergraph matchings}, Combin. Probab. Comput. 29 (2020), 868--885.
\bibitem{GRWW} P. Gao, R. Ramadurai, I. M. Wanless and N. Wormald, \href{https://doi.org/10.1017/S0963548320000620}{Full rainbow matchings in graphs and hypergraphs}, Combin. Probab. Comput. 30 (2021), 762--780.
\bibitem{KRS} A. B. Kilic, A. Ravagnani and F. Salizzoni, \href{https://doi.org/10.48550/arXiv.2508.02586}{The length of functional batch and PIR codes}, arXiv:2508.02586 (2025).
\bibitem{LN} R. Lidl and H. Niederreiter, \emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and its Applications 20, Cambridge University Press, 1997. \href{https://doi.org/10.1017/CBO9780511525926}{DOI}.
\bibitem{MB} C. Munuera and M. Barbier, \href{https://doi.org/10.3934/amc.2012.6.273}{Wet paper codes and the dual distance in steganography}, Adv. Math. Commun. 6 (2012), 273--285.
\bibitem{Pavese} F. Pavese, \href{https://arxiv.org/abs/2305.13838}{On 4-general sets in finite projective spaces}, arXiv:2305.13838 (2023). \href{https://doi.org/10.1007/s10801-025-01383-w}{journal DOI}.
\bibitem{PS} N. Pippenger and J. Spencer, \href{https://doi.org/10.1016/0097-3165(89)90074-5}{Asymptotic behavior of the chromatic index for hypergraphs}, J. Combin. Theory Ser. A 51 (1989), 24--42.
\bibitem{SHO} M. Shi, T. Helleseth and F. \"Ozbudak, \href{https://doi.org/10.1109/TIT.2023.3296754}{Covering radius of generalized Zetterberg type codes over finite fields of odd characteristic}, IEEE Trans. Inform. Theory 69 (2023), 7025--7048.
\bibitem{SLHO} M. Shi, S. Li, T. Helleseth and F. \"Ozbudak, \href{https://arxiv.org/abs/2411.14087}{Determining the covering radius of all generalized Zetterberg codes in odd characteristic}, arXiv:2411.14087 (2024). \href{https://doi.org/10.1109/TIT.2025.3544025}{journal DOI}.
\bibitem{XY} H. Yan and M. Xiong, \href{https://arxiv.org/abs/2510.25295}{On covering radius of generalized Zetterberg codes}, arXiv:2510.25295 (2025). \href{https://doi.org/10.1109/TIT.2026.3716210}{journal DOI}.
\bibitem{YY} L. Yohananov and E. Yaakobi, \href{https://doi.org/10.1109/TIT.2022.3162158}{Almost optimal construction of functional batch codes using extended simplex codes}, IEEE Trans. Inform. Theory 68 (2022), 6434--6451.
\bibitem{ZYE} Y. Zhang, E. Yaakobi and T. Etzion, \href{https://arxiv.org/abs/1901.01605}{Bounds on the length of functional PIR and batch codes}, arXiv:1901.01605 (2019). \href{https://doi.org/10.1109/TIT.2020.2977631}{journal DOI}.
\bibitem{Pavese26} F. Pavese, \href{https://doi.org/10.48550/arXiv.2605.22289}{$(r,s)$-sets from Desarguesian ovoids}, arXiv:2605.22289 (2026), Theorem 1.1(iii).
\end{thebibliography}
\end{document}